\documentclass[11pt]{amsart}
\ifdefined\pdfoutput\pdfoutput=1\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.25in,textheight=9in,centering,headheight=14pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,tabularx,array,longtable,multirow}
\usepackage{xcolor,graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,patterns,decorations.pathreplacing,matrix,backgrounds}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{caption}
\definecolor{Ink}{HTML}{22364B}
\definecolor{Blue}{HTML}{285D8F}
\definecolor{Teal}{HTML}{007D79}
\definecolor{Rust}{HTML}{A64836}
\definecolor{PaleBlue}{HTML}{EDF3F8}
\definecolor{PaleTeal}{HTML}{EAF5F2}
\definecolor{PaleRust}{HTML}{F9EEE9}
\definecolor{Ochre}{HTML}{A5752E}
\definecolor{PaleOchre}{HTML}{F7F0E4}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=Blue,citecolor=Blue,urlcolor=Blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdfsubject={Mathematics; eren321@gmail.com}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}

\newtheorem{question}[theorem]{Question}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{remark}
\numberwithin{equation}{section}
\setlist{itemsep=3pt,topsep=5pt}

\tikzset{>=Latex, every node/.style={font=\small}, map/.style={->,thick,Blue}, block/.style={draw=Blue,rounded corners=2pt,fill=PaleBlue,inner sep=5pt,align=center}, note/.style={align=left,font=\footnotesize}, edge/.style={thick,Blue}}
\allowdisplaybreaks[1]
\title[Spectral completeness for cyclic quantum chains]{Spectral completeness and eigenline modules for cyclic quantum chains}
\author{Eren Ercan}
\hypersetup{pdftitle={Spectral completeness and eigenline modules for cyclic quantum chains}}
\email{eren321@gmail.com}
\date{}
\newcommand{\F}{\mathbf F}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\A}{\mathbf A}
\newcommand{\PP}{\mathbf P}
\newcommand{\C}{\mathbf C}
\newcommand{\Z}{\mathbf Z}
\newcommand{\OO}{\mathcal O}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Hilb}{\operatorname{Hilb}}
\newcommand{\divi}{\operatorname{div}}
\begin{document}
\begin{abstract}
For every cyclic companion chain of range $p$, period $M>2p$ and root order $N\ge2$, the full joint spectral cover in an irreducible central sector is integral and normal over the entire affine coupling space. The physical module is rank-one reflexive and maximal Cohen--Macaulay, and its polynomial commutant is the charge algebra. We identify every labelled scalar fibre with an open of a compactified Jacobian with flags. The map is flat and its fibres are irreducible precisely when the curve is smooth at the boundary. A polynomial matrix detects the regular action at individual characters, including singular points. For any pattern of zero couplings, $s$ surviving interior coefficients give $N^s$ generic characters with equal multiplicities. For qubits the parity of a theta characteristic gives the adjoint sign in every period. We determine multiplicities at all specializations, the normalization and conductor with only the product symmetry fixed, and the solution count for the periodic free-fermions-in-disguise equations.

\end{abstract}
\maketitle
\tableofcontents
\section{The joint spectrum}
Let $k=p+1\ge2$, $M>2p$, and let $q$ be a primitive $N$th root. In a full irreducible central sector of the complex algebra
\[
 h_i^N=1,\quad h_i h_j=q^{-\epsilon_{ij}}h_jh_i,\qquad
 \epsilon_{i,i+s}=1\quad(1\le s\le p)
\]
with cyclic indices, skew extension and other entries zero, let $Y_i=b_i h_i$. Put
\[
 d=\gcd(M,k),\quad e=\gcd(M,p),\quad c=d+e-1,\quad
 g=(M-c)/2,\quad D=N^g. 
\]
Use the polynomial coupling ring $R=\C[b_0,\ldots,b_{M-1}]$.
The region of indices is the lattice triangle $\Delta$ with vertices $(0,0),(1,0),(k,M)$. At $(a,l)$ take all size-$l$ subsets $S$ meeting every cyclic $p$-window in at least $a-1$ sites and every $k$-window in at most $a$. Put
\[
 T_a(u)=\sum_l t_{a,l}u^l,\qquad
 t_{a,l}=(-1)^{al}\sum_S q^{-w(S)}\prod_{i\in S}^{\nearrow}Y_i,
\]
where $w$ counts pairs $i<j$ in $S$ with $j-i\ge M-p$. Thus $T_0=1$ and $t_{1,1}=-\sum Y_i$. These are the column transfer coefficients. At $q=-1$ the reflected convention uses $T_a((-1)^{a-1}u)$. Write $A$ for the unital $R$-algebra generated by the coefficients in $\End_R(V)$, where $V$ is the constant physical module.

\begin{maintheorem}\label{global}
For every sector, $V$ has $R$-rank $D$ and $X=\Spec A$ is a normal integral complete intersection, finite free of degree $D$ over $\A^M$. It has the norm presentation of Section~\ref{norm}. The $A$-module $V$ is maximal Cohen--Macaulay, reflexive of rank one, and
\[
 \End_A(V)=A.
\]
The generic joint field thus has degree $D$ over the amplitude field. At every coupling the joint multiplicity of a character in the physical representation equals its local length in the norm fibre.
\end{maintheorem}
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}p{.39\linewidth}X@{}}\toprule
Data & Consequence\\\midrule
All nonzero scalar weights & Flat labelled map. A boundary singularity of intersection length $m$ gives at least $m$ components \ref{flags}\\
Any prescribed zero set & Rank $N^s$ on that subspace and multiplicity $N^{g-s}$ times local length \ref{missing}\\
Any individual joint character & The regular action is equivalent to nonvanishing of the matrix \eqref{cas}, including at collisions \ref{test}\\
Qubit adjoints & Interior lattice points give the parity of the theta characteristic and the symmetry of the form \ref{spin}\\
One fixed product character & Normalization, conductor and multiplicities at every coupling \ref{top}\\\bottomrule
\end{tabularx}
\end{center}
At nonzero amplitudes a smooth scalar curve gives the regular action on the full fibre, even with repeated boundary labels. At the origin the formal fibre has length $D$ at one point and all positive-degree physical charges vanish. Its physical commutant is the full matrix algebra. Over a smooth point of the total cover the module is a line, so even the nilpotents of the local fibre act by multiplication. The distinction matters whenever one tries to recover eigenvectors from the spectral equations.

\subsection{Previous results}
The quantum hungry Volterra system and the periodic reflected hierarchy are due to earlier work \cite{IH,ZPC}. Sergeev \cite[Theorem 3 and (52)--(53)]{S} relates a column determinant to a classical spectral polynomial and isolates an auxiliary Weyl pair. We give the proof for the three entries per column used here, including the kernel independence under this specialization. Pakuliak and Sergeev \cite[Proposition 1]{PS} treat arbitrary orders for relativistic Toda. Grosjean and Niccoli \cite{GN} obtain completeness by separation of variables for cyclic $\tau_2$ representations in general position. Inoue, Kuniba, Terashima and Yagi \cite{IK} prove a Frobenius relation at odd order with mixed boundary conditions. For the periodic Baxter--Fendley clock chain, Li, Liu and Batchelor \cite[Corollary 6.1 and Proposition 6.4]{LLB} give the sector count $N^{L-1}$ and identify the energy resultant, including polynomial continuation. This is a direct precedent at range one and even period $2L$. We keep the simultaneous coefficient scheme, its action and the full centre at arbitrary range.

The inverse map uses determinantal representations and the labelled dimer construction \cite{Beau,Fock,GGK}. The flags below are the local modifications familiar from parabolic Hitchin fibres \cite{Yun}. We determine which flags and vanishings recover the prescribed cyclic matrix, including the case of repeated labels on singular curves. This gives a way to prove normality over nonzero couplings. A different argument, using the minimum costs of cyclic words, controls all coordinate subspaces.

\section{Fusion and the central coordinates}
The integral radical of $\epsilon$ has basis the indicators of the classes modulo $d$ and all but one of those modulo $e$. Indeed its circulant symbol times a Laurent unit is $(t^p-1)(t^k-1)/(t-1)$. The gcd with $t^M-1$ has degree $c$ over every field. The two numerator factors share only $1$, simple in at least one of them even in positive characteristic. Thus the rank is constant modulo every prime and the nonzero Smith factors are one. The displayed periodic vectors are in the radical. Every pair of residues occurs, so differences along rows and columns of the residue rectangle recover integral coefficients with one redundant constant removed. This proves saturation. Splitting off integral symplectic pairs gives $g$ Weyl pairs in each central block, hence dimension $D$ even at composite order.

The support bounds give $\lceil (a-1)M/p\rceil\le l\le\lfloor aM/k\rfloor$ for $1\le a\le k$. The successive differences of $\lfloor jl/M\rfloor$ attain each allowed size. At equality on either sloping side every corresponding window count is constant, so the supports there are unions of residue classes modulo $d$ or $e$. Their words are central. In scalar coordinates $c_i=b_i^N$ retain the labels
\[
 A_r=\prod_{i\equiv r\ (d)}c_i,\qquad B_s=\prod_{i\equiv s\ (e)}c_i,\qquad \prod A_r=\prod B_s .
\]
Off the coordinate hyperplanes they form a torus of dimension $c$. In the quantum sector the boundary words are fixed phases times products of the corresponding $b_i$. Choosing one normalized central word of order dividing $N$ for each radical basis element gives an \'etale lift of the label torus by $N$th powers. There are $g$ interior points by Pick's formula.

\subsection{Commutation}
Here are details that allow specialization at any root order. First use generic $q$ and independent site pairs $ZX=qXZ$. Represent $Y_j=b_jX_j\prod_{s=1}^p Z_{j-s}$, faithfully on the word algebra by the $X$ exponents. The local matrix on colours $0,\ldots,k-1$ is
\[
 L(u)=E_{00}+\sum_{j<k-1}E_{j+1,j}Z-u E_{0,k-1}X .
\]
For $R(u,v)=\sum D_{ab}E_{aa}\otimes E_{bb}+\sum_{a\ne b}S_{ab}E_{ab}\otimes E_{ba}$ take $D_{aa}=u-qv$ and
\[
 (D_{ab},S_{ab})=\begin{cases}(q(u-v),(1-q)u)&a<b,\\
 (u-v,(1-q)v)&a>b.\end{cases}
\]
Then $R L_1(u)L_2(v)=L_2(v)L_1(u)R$. For two shifts a wrap reverses colour order, compensated by $ZX=qXZ$ and the ratio $u/v$ in the exchanged channel. Without a wrap the order is unchanged. Two holds are scalar. For one hold the two endpoint conditions are
$(u-v)+(1-q)v=q(u-v)+(1-q)u=u-qv$, or these multiplied by the wrap parameter. These exhaust the paths. For the swap $P$ we have $PR=(u-v)T+(1-q)vI$ with $T=1$ on equal colours and $\left(\begin{smallmatrix}0&1\\q&1-q\end{smallmatrix}\right)$ on an increasing pair and its reverse. This tensor-word Hecke action satisfies the braid relation (apply the adjacent swaps on the six orders of three colours, identifying equal colours with eigenvalue one), and $(T-I)(T+qI)=0$, giving Yang--Baxter by expansion.

For the reversed product $L_a(uq^{1-a})\cdots L_1(u)$ use the columns
$\sum_\sigma(-q)^{-\mathrm{inv}(\sigma)}|i_{\sigma(1)},\ldots,i_{\sigma(a)}\rangle$ on strictly increasing $a$-sets. They span the intersection of adjacent channel images of $R(\alpha,\alpha/q)P$, since these exclude equal colours and impose the adjacent ratio $-q^{-1}$. The usual fusion argument \cite{KRS} exchanges two strings by consecutive cross-string $R$ moves. Yang--Baxter transports each internal channel through the exchange. All cross factors are generically invertible, so the intersections, of the same dimension, are identified. Taking the two auxiliary traces yields commutativity.

Explicitly a shift without wrap gives $Z^a$ and a hold gives $Z^{a-1}$. A wrap at position $j$ gives $-u q^{a-2j+1}XZ^{a-1}$ multiplied by $(-q)^{2j-a-1}$ from reordering, hence $(-1)^a uXZ^{a-1}$. A simultaneous hold and wrap cancels on interchanging their positions $j<l$ since the inversion change is $2(l-j)-1$ and the physical factors compensate the $q$ power with opposite total sign. For wrap indicators $w_j$, occupation before site $j$ at colour $i>0$ is $w_{j+k-1-i}$ and the hold indicator is $a-\sum_{s=0}^{k-1}w_{j+s}$. These recover precisely the two window constraints and a unique path. In site order the resulting word is $\prod X_j^{w_j} Z_j^{\sum_{s=1}^p w_{j+s}}$, with the amplitude factors restored by replacing $u$ at site $j$ by $b_ju$. Reordering gives the stated $q^{-w(S)}$. The commutators vanish as Laurent polynomial word identities and specialize without any assumption on semisimplicity of the auxiliary modules.

\section{The cyclic norm}\label{norm}
Set $\sigma=(-1)^{N-1}$. Write $\Phi_a(u;c)$ for $T_a$ at $q=1$ with commuting $Y_i=c_i$. Use independent auxiliary matrices $U=u\,\mathrm{diag}(q^j)$ and $W e_j=v e_{j+1}$ on $N$ cyclic indices. We claim
\begin{equation}\label{det}
 \det_{\rm aux}\left(\sum_{a=0}^k W^a T_a(q^{a-1}U)\right)
 =\sum_a \sigma^a v^{Na}\Phi_a(u^N;c).
\end{equation}
\begin{proof}
Take independent onsite Weyl pairs $A_j' B_j'=q^{-1} B_j'A_j'$ and form the column determinant $J$ with entries $1,-A_j',B_j'$ in rows $j,j+1,j+k$ of column $j$. Different columns commute. Put
\[
 P=\prod A_j',\quad H_j=\left(\prod_{r=0}^p A_{j+r}'{}^{-1}\right)B_j',
 \quad Q=\left(\prod_{r=0}^p A_{-r}'{}^{-1}\right)B_0'.
\]
Take $U=Q,W=-P,Y_i=Q^{-1}H_{-i}$. Exponent pairing gives precisely the physical and auxiliary relations with mutual commutation. This lattice embedding is primitive. The $H_j$ give the identity block in the $B'$ exponents. After their elimination $P,Q$ give the constant vector and a difference of arc indicators, with a unit minor at $0,1$.

For jump set $S$ using $B'$ the unit-step indicators are $a-\sum_{r=0}^p1_S(j-r)$ by cut conservation at winding $a$. Thus the permitted sets after reflection are precisely our supports. The permutation sign including the unit-step minus signs is $(-1)^{a(|S|+1)}$. One way to see this is to regard the $a$ strands crossing a cut as an exterior power of the scalar recurrence $\psi_j=\psi_{j-1}-u c_{j-1}\psi_{j-k}$. A wrap moves the last strand to first, contributing $(-1)^{a-1}$ times the recurrence minus. The characteristic determinant contributes $(-1)^a$ at winding $a$. Equivalently the recurrence determinant is $\det(I-w\,\mathcal M)$ for the $k$-step state monodromy $\mathcal M$ and twist $\psi_{j+M}=w^{-1}\psi_j$, by eliminating successive states with unit pivots. This argument compares individual monomials, which determine the jump set. Putting the $A'$ before $B'$ gives one $q^{-1}$ for each close nonwrapping pair in the reflected increasing word. Together with its wrap phase this is $q^{-(a-1)|S|}$ since each selected site has $a-1$ selected predecessors in range. Thus $J=\sum W^a T_a(q^{a-1}U)$.

Write $\alpha_j=(A_j')^N,\gamma_j=(B_j')^N$. The ordinary scalar determinant $F$ with entries $1,-\alpha_j,\sigma\gamma_j$ is irreducible. It is multiaffine, specializes to $1-\prod\alpha_j$ at $\gamma=0$, and the coefficient of $\prod\alpha_j$ is constant. On $F=0$ take a general left nullvector $\Psi$ and choose $\psi_j^N=\Psi_j$ modulo common scaling. Each $\psi_j-\psi_{j+1}A'_j+\psi_{j+k}B'_j$ has determinant $\Psi_j-\alpha_j\Psi_{j+1}+\sigma\gamma_j\Psi_{j+k}=0$ by the diagonal and shift realization. Tensoring its left kernels gives a left kernel of $J$, by replacing a row by the $\psi$-weighted sum. The $N^{M-1}$ choices are independent at $B'=0$, $\prod\alpha_j=1$ with diagonal $A'$ where they give distinct basis strings. Here $\partial F/\partial\alpha_0\ne0$, and the simple local kernel lines and the chosen nonzero roots continue locally, proving generic independence. Thus $F^{N^{M-1}}$ divides $\det J$. Conjugation invariance makes this a polynomial in $\alpha,\gamma$ of degree at most $N^{M-1}$ in each. Each variable occurs in $F$, and evaluation at zero gives $\det J=F^{N^{M-1}}$.

Now $H_j^N=\sigma\gamma_j/\prod_{r=0}^p\alpha_{j+r}$ and $-\prod\alpha_j=\sigma W^N$. The scalar expansion just proved gives the right side of \eqref{det} as $F$ with $c_i=Y_i^N$. Primitivity allows $U^N,W^N$ to be independent variables over the field of all $c_i$, and the embedded word basis stays independent modulo $N$. The generic quantum Laurent torus localized at its centre is a division algebra, being a finite-dimensional domain. Its commuting coefficients generate a separable field there. After splitting, every central sector and every transfer character occurs by the faithful word embedding. Their auxiliary determinants multiply, with multiplicities, to $\det J$. Each is a polynomial in $U^N,W^N$ by conjugation. The scalar triangle is indecomposable under integral Minkowski addition, since no segment can contribute parallel edges and two triangles cannot split the unit edge. Thus $F$ is absolutely irreducible in these two variables. Each factor has constant term one and edge $1+\sigma W^N$, so equals $F$. This proves \eqref{det} by injectivity of localization and polynomial continuation.
\end{proof}

Define $\mathcal A$ by replacing each interior coefficient in \eqref{det} by a variable $x_{a,l}$, retaining the sector values at the boundary, and equating interior coefficients. Boundary identities involve only boundary data by convexity. Each determinant monomial at $(a,l)$ uses $N$ points with mean $(a,l)$. The pure power coefficient is $\sigma^{a+l}$ by the two auxiliary determinants. Weight lattice points by a common integral multiple of $\rho^2-|z-z_0|^2$, where $z_0,\rho$ are circumcentre and radius. This is positive away from the vertices and strictly concave. Assigning specialized boundary coefficients weight zero only decreases mixed weights. Thus the monic equations have pairwise coprime leading powers $x_{a,l}^N$. The monic division algorithm gives a free $R$-basis of the $D$ bounded monomials and a complete intersection. There is a unital map $\mathcal A\to A$. We will prove it is an isomorphism by normality and connectedness.
\section{The inverse map on every scalar curve}\label{scalar}
Put $c_i=b_i^N\ne0$. The scalar map $f:(\C^*)^M\to S$ records the individual labels $A_r,B_s$ and the $g$ interior coefficients of
\[
 F_c(u,w)=\sum_a(-w)^a\Phi_a(u;c).
\]
The base $S$ is the label torus times $\A^g$. The edge polynomials are determined by the labels. Each prescribed curve $C$ in the toric surface of $\Delta$ is integral by indecomposability, misses the vertices, and has planar singularities and arithmetic genus $g$. The last assertion follows by toric adjunction, or by the Hilbert polynomial of the polygon. Write $O$ for its simple point on the unit edge. Write $Q_j,P_j$ for the points with labels $A_{j-1\bmod d},B_{j-1\bmod e}$, respectively. These are lists with repetitions. In the edge coordinates they satisfy
\begin{equation}\label{edgeval}
 (-1)^{M/d}A_{j-1} (u^{M/d}w^{k/d})(Q_j)=1,\qquad
 B_{j-1}(u^{M/e}w^{p/e})(P_j)=1 .
\end{equation}
The cyclic blocks below also give these formulas. Let $E_Q,E_P$ be the effective Cartier divisors cut out by the corresponding two sides. At a point repeated $m$ times the local intersection has length $m$.
\[
 \divi w=(M/d)E_Q-(M/e)E_P,\qquad
 \divi u=O+(p/e)E_P-(k/d)E_Q .
\]
These are Cartier identities, including at singular points.

\subsection{Flags along the two sides}
Start with a torsion-free rank-one sheaf $G_0$ of degree $g$ on $C$. At the $Q$ side choose a chain of enlargements, and at the $P$ side a chain of submodules, as follows. In these formulas we work locally along the indicated side, inside the meromorphic sheaf of $G_0$:
\begin{equation}\label{chains}
\begin{aligned}
 G_0\subset G_1\subset\cdots\subset G_d=G_0(E_Q),
 &\qquad G_j/G_{j-1}\simeq\C_{Q_j},\\
 G_0\supset G_1\supset\cdots\supset G_e=G_0(-E_P),
 &\qquad G_{j-1}/G_j\simeq\C_{P_j}.
\end{aligned}
\end{equation}
Extend periodically by these Cartier twists and keep $G_j=G_0$ off the two sides. The two independent modifications define global sheaves of degree $g$ with $G_{j+M}=w^{-1}G_j$. In families the successive quotients are lines on the prescribed constant sections, so the function action on each is evaluation there. These data form a projective flag scheme over the compactified Jacobian, by taking flags in $G_0(E_Q)/G_0$ and $G_0/G_0(-E_P)$ with the indicated actions. Indeed the two quotients are flat over the parameter by fibrewise injectivity, of ranks $d,e$ after pushforward. One can rigidify at $O$ to use a universal sheaf.

\begin{maintheorem}\label{flags}
The map $f$ is faithfully flat. Each labelled fibre is a local complete intersection of pure dimension $g$, isomorphic as a scheme to the open in \eqref{chains} given by
\begin{equation}\label{open}
                      H^0(G_j(-O))=0\qquad (j\bmod M).
\end{equation}
It is irreducible if and only if $C$ is smooth at its boundary. If its distinct boundary singularities have intersection lengths $m_1,\ldots,m_h$, at least $\prod_i m_i$ components contain a nonempty smooth open. At any point where $G_0$ is invertible off the boundary and at each boundary point some $G_j$ is locally free, $f$ is smooth. The index may depend on the point. For smooth boundary, $f$ is smooth precisely at invertible spectral sheaves, equivalently when the plane matrix has corank one everywhere on the torus curve.
\end{maintheorem}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\node[anchor=west,text=Ink] at (0,3.75) {$xy=0,\quad t=x+y,\quad R=\C[[x,y]]/(xy),\quad \mathfrak m=(x,y)$};
\begin{scope}[shift={(1.7,1.85)}]
\draw[Blue,very thick] (-1.15,0)--(1.15,0) (0,-1.13)--(0,1.13);
\draw[Rust,dashed,thick](-1.02,1.02)--(1.02,-1.02);
\fill[Ink](0,0)circle(2pt);
\node[anchor=west,text=Rust] at (.92,-.87){$t=0$};
\node at (0,-1.5){$R/tR=\C[x]/x^2$};
\end{scope}
\draw[Ink!40](3.8,.1)--(3.8,3.45);
\foreach \y/\str/\col in {2.75/{R\supset\mathfrak m\supset tR}/Blue,1.05/{t^{-1}\mathfrak m\supset R\supset\mathfrak m}/Teal}{
\node[anchor=west,text=\col] at (4.25,\y){$\str$};
\draw[\col,thick](8.2,\y-.29)rectangle(12.7,\y+.29);
\fill[\col!16](8.21,\y-.28) rectangle(10.45,\y+.28);
\draw[\col,thick](10.45,\y-.29)--(10.45,\y+.29);
\node at (9.33,\y){length $1$};\node at (11.59,\y){length $1$};}
\node[anchor=west] at (4.25,2.06){The first module is free.};
\node[anchor=west] at (4.25,.32){The middle module is free.};
\end{tikzpicture}
\caption{A boundary node with two equal labels. A full turn multiplies the lattice by a local boundary equation $t$. The two choices of a free term give disjoint opens. If consecutive terms were both free, their quotient would make the maximal ideal principal.}
\end{figure}

\subsection{From the plane matrix to the flags}
Put $w=(r/z)^M$ and $u=vz^{k-1}/r^k$. Multiplying $u^lw^a$ by $z^M$ gives $v^lr^{Ma-kl}z^{M-Ma+pl}$. The homogenized scalar determinant has matrix
\begin{equation}\label{Kmat}
 K_{ij}=z\delta_{ij}-r\delta_{i,j-1}+v c_{j-1}\delta_{i,j-k}.
\end{equation}
This follows from the scalar recurrence in Section~\ref{norm}. The action $(r,v,z)\mapsto(\zeta r,\zeta^kv,z)$, $\zeta^M=1$, has invariant torus characters generated by $u,w$. The same fan in the corresponding two lattices gives a finite quotient $\pi:\widetilde C\to C$ of the plane determinant curve. It is a torsor on the torus and at $O$. The stabilizer orders on $r=0,z=0$ are $d,e$. Locally at the first side the quotient adjoins a $d$th root of the normal parameter up to a unit, after an \'etale change along the edge. Indeed $r/z$ has weight one and the nonzero coordinate $v/z$ has weight $k$. At the second side use $z/r$ and $v/r$ of weights $-1,p$.

Use the resolution
\[
 0\longrightarrow\OO_{\PP^2}(-2)^M\xrightarrow K
 \OO_{\PP^2}(-1)^M\longrightarrow i_*\mathcal E\longrightarrow0 .
\]
The adjugate puts the cokernel on $\widetilde C$. The resolution gives purity, and the generic rank is one on every component since the curve is generically reduced. Assign character $j$ to generator $j$ in both terms. Write $F_j,G_j,J_j$ for the character-$j$ summands of $\pi_*\mathcal E(t)$ for $t=0,1,2$ respectively. Purity and descent on the generic torsor give torsion-free sheaves of rank one. The resolution gives $h^1=0$ and $h^0=0,1,2$, respectively, since in the last twist each character has three linear monomials and one relation.

Multiplication by $z,r,v$ maps $G_j,G_{j-1},G_{j-k}$ into $J_j$, with respective cokernels the length-one sheaves at $P_j,Q_j,O$. At $r=0$ the columns fall into classes modulo $d$ with products $A_{j-1}$. At $z=0$ reindex column $i+1$ by $i$, giving step $p$ and products $B_i$, with $r e_i$ of character $i+1$. Each cyclic block has a simple orbit of roots and its quotient carries the indicated character on the stabilizer. This gives \eqref{edgeval} and separates the blocks even when their roots coincide. At $v=0$ the cyclic difference matrix gives a free orbit. The same last calculation one twist earlier gives $F_{j-k}=G_j(-O)$.

Divide the character $j$ part in twist $a$ by the rational frame $z^a(r/z)^j$. In these frames the three maps are $1,1,u$. Along $Q$, $J_j=G_j$ and $G_{j-1}\subset G_j$. Advancing by $d$ divides the lattice by the normal parameter, because a nonvanishing power of $v/z$ identifies the characters differing by $d$ there. At $P$ use $v/r$ and the reverse normal coordinate. This gives precisely \eqref{chains}. The construction works over the scheme fibre. Fibrewise injectivity gives relative flatness of the cokernel, finite pushforward and the character projectors preserve it, and the cyclic blocks compute the quotients over the base ring.

\subsection{Recovering the coefficients}
Given the flags, set $J_j=G_j+G_{j-1}$ inside the common meromorphic sheaf. The two modifications have disjoint supports. Their periods and the divisors of $u,w$ give
\[
 uG_{j-k}=J_j(-O),\qquad
 G_j\cap G_{j-1}=u^{-1}G_{j+p}(-O).
\]
For instance on $Q$ the second right side shifts the index by $p-k=-1$, while at $P$ it leaves the index $j$. Thus \eqref{open} makes the intersection acyclic. The evaluation at $O$ identifies $H^0(G_j)$ with the common fibre there by Riemann--Roch. The sections $\psi_j$ normalized to one satisfy $\psi_{j+M}=w^{-1}\psi_j$. In $H^0(J_j)$ the two sections $\psi_j,\psi_{j-1}$ are independent, and the third line $uH^0(G_{j-k})$ is the kernel of evaluation at $O$. This gives unique nonzero $c_{j-1}$ with
\begin{equation}\label{rec}
             \psi_j-\psi_{j-1}+u c_{j-1}\psi_{j-k}=0 .
\end{equation}
All ranks, evaluations and normalizations commute with base change.

The determinant consequently vanishes on $C$. This holds in families as well. The normalized kernel is nonzero on a dense open in the smooth torus of each fibre, so the determinant restricts to zero there. Restriction of functions from the fixed integral curve to such an open is injective also after scalar extension to a local Artin base. The prescribed polynomial and this determinant have the same polygon and unit edge, hence agree. Equivalently, the kernel of restriction on the vector space of polygon polynomials is the line of the defining section and remains so by flat extension over $\C$. To see individual labels, reduce \eqref{rec} in $G_j/G_{j-1}$ at $Q_j$ and in $G_{j-1}/G_j$ at $P_j$. The surviving sections give generators by independence in $H^0(J_j)$. Cycling by $k$ or $p$ respectively and using $w$-periodicity gives \eqref{edgeval}, now for the recovered products.

For clarity, we verify the inverse on sheaves, including infinitesimal families. The lattices $G_j$ reconstruct an equivariant sheaf $\mathcal B$ on $\widetilde C$ in twist one. Off the sides use descent along the torsor. Near $Q$ put the $j$th lattice in the frame $z(r/z)^j$. Multiplication by $r/z$ is the inclusion $G_j\subset G_{j+1}$, while multiplication by $v/z$ is the isomorphism $u:G_j\to G_{j+k}$ there. Near $P$ the operators $z/r,v/r$ are the inclusion $G_j\subset G_{j-1}$ and the isomorphism $u:G_j\to G_{j+p}$. These formulas define modules over the plane coordinate rings, since all relations hold meromorphically and the lattices embed there. Periodicity identifies indices modulo $M$. They agree on overlaps by the frames. This also proves family flatness by the direct sum of the flat lattices under finite pushforward. Locally the lattices embed after inverting the boundary equation, which is fibrewise regular.

Now $\mathcal B(-1)$ is acyclic by \eqref{open}, since $v$ identifies its characters with $G_j(-O)$. The sheaf $\mathcal B$ is generated by its $M$ sections by Castelnuovo--Mumford regularity. Equation \eqref{rec} gives a surjection from the cokernel of $K$ in twist one to $\mathcal B$. Both have Hilbert polynomial $M(t+1)$, by the resolution on one side and the generic ranks and acyclicity on the other. The surjection is therefore an isomorphism on fibres, and by flatness and Nakayama in families. Conversely the original column sections agree and are nonzero at $O$, so their normalized relation recovers the original coefficients. This proves the isomorphism of schemes.

\subsection{Dimension and components}
\begin{proof}[Completion of the proof of Theorem~\ref{flags}]
We first bound the dimension of the flag scheme by $g$. At a singular point write the completed local ring as
\[
 B=\C[[t]][y]/(P(t,y)),\qquad P(0,y)=y^m ,
\]
using a local equation $t$ of the side, or a general linear coordinate at a torus singularity. This is Weierstrass preparation. The polynomial is separable over $\C((t))$ since the germ is reduced. Put $\widetilde B$ for the normalization and $\delta_B=\dim_\C(\widetilde B/B)$. A rank-one torsion-free module in the total fraction ring is a $\C[[t]]$-lattice stable under multiplication by $y$. At a boundary point we also have a full periodic lattice chain of length $m$, stable under $y$. Indeed one keeps just the steps supported at that point and may reverse the indexing. On each one-dimensional quotient $y$ acts by zero at closed points.

These are the affine Springer conditions for the regular semisimple operator $y$ on the generic algebra, in the affine Grassmannian or full affine flag variety of $\mathrm{GL}_m$. In either case their dimension is $\delta_B$, by the Kazhdan--Lusztig and Bezrukavnikov dimension theorem \cite[\S2.5]{YunL}, \cite[proof of Corollary 2.4.2]{Yun}. To see the normalization of the formula, if there are $b$ branches its value is
\[
 \tfrac12\bigl(v_t(\operatorname{disc}P)-(m-b)\bigr).
\]
The discriminant of the normalization has valuation $m-b$ by tame ramification, and the index of $B$ adds $2\delta_B$ by change of basis in the trace form. Only the dimension of the reduced local space is used here.

For the global bound, pull $G_0$ to the normalization modulo torsion, giving a line bundle $L'$. Viewed inside its pushforward, $G_0$ contains the conductor times that pushforward, because locally its generators span over the normalization. Thus the colengths are bounded and there are finitely many possible degrees of $L'$. For each degree choose local frames for the restriction of the universal line bundle to the conductor neighbourhoods, enlarging them by one boundary twist for the flags. Such frames exist locally on the Picard variety since the neighbourhoods are finite and supported on finitely many points. The intermediate lattices and flags are then parametrized by bounded pieces of the local spaces above. Conversely they glue by inverse image in the pushforward, giving a covering by images of these parameter spaces. Hence the dimension is at most
$g(C^\nu)+\sum\delta_B=g$, where here $C^\nu$ denotes the normalization of $C$.

One may prescribe a free term at any one position of the local periodic chain at each boundary point. Starting from a free term, the rest of the flag is unique. Modulo $t$ it is the flag of ideals of $\C[y]/y^m$ in the given order. This uniqueness holds scheme-theoretically with our convention on the quotients. Multiplication by $y$ must take each term into the next smaller one, and the ranks force equality with the powers of $y$ by Nakayama. Equivalently, choose the indicated term locally at each boundary point and $G_0$ elsewhere, gluing them by their common restriction off the points. Where this sheaf is a line bundle we obtain a Picard torsor of the degree fixed by the chosen modifications, with inverse given by the unique flags. These are open conditions. They require local freeness away from the boundary as well. For example, the glued sheaf is defined in families by the corresponding finite modifications and its nonfree locus projects to a closed subset by properness.

Each such open meets \eqref{open}. Twist by degree-zero line bundles. For any rank-one torsion-free sheaf of degree $g-1$, first add $g$ smooth points. Duality gives vanishing of $H^1$ in degree $2g-1$, since a nonzero map to the dualizing sheaf would be injective. Remove $g$ smooth points imposing independent conditions successively. This gives a twist without sections. Irreducibility of $\Pic^0(C)$ allows all finitely many vanishings simultaneously. Thus every labelled datum occurs and the indicated opens are smooth of dimension $g$.

Every component of a fibre has dimension at least $M-\dim S=g$ by the number of equations. The upper bound proves purity, the local complete intersection assertion and flatness by miracle flatness. The fibre criterion gives smoothness on the opens just constructed. At a singular boundary point no two distinct terms modulo the local period can be free. Otherwise multiplication by $t$ on a free term factors through a second free term, with both maps nonunits. This contradicts $t\notin\mathfrak m_B^2$, since the defining plane equation has no linear term. The $m$ choices of a free term are therefore disjoint. Taking independent choices proves the lower bound on components.

\phantomsection\label{compact}At smooth boundary points the modifications are forced Cartier twists. Put $D_0=Q_0$ and $D_j-D_{j-1}=Q_j-P_j$. Then $G_j=L(D_j)$ for $L=G_0(-D_0)$ of degree $g-1$. The fibre becomes
\[
 \bigl\{L\in\overline{\Pic}^{\,g-1}(C):
       H^0(C,L(D_j-O))=0\ \text{for every }j\bmod M\bigr\}.
\]
For an integral planar curve this compactified Jacobian is reduced and irreducible, with smooth locus the line bundles \cite[Theorem A]{MRV}. Thus the fibre is irreducible in this case, and $f$ is smooth precisely at invertible $L$. In the torus, descent along the torsor and Nakayama identify this condition with corank one of \eqref{Kmat} everywhere on the torus curve.
\end{proof}

\begin{example}\label{six}
Take $M=6,k=3$ and $c=(1,1,1,2,2,3)$. Then
\[
 F_c=1-w+10uw-7u^2w+8u^3w^2+16u^4w^2-12u^6w^3.
\]
At $u=x^{-1},w=tx^2$, restriction to $x=0$ gives $-(2t-1)^2(3t-1)$ and the normal derivative at $t=1/2$ is $7$. The other side has distinct labels. On the plane, $r=0,v=1,z^2=2$ gives two singular cyclic blocks and corank two. The labelled differential has rank five, whereas replacing the three $A$ labels by their symmetric functions lowers it to four. Indeed the coefficient of $uw$ and $A_0,A_1,A_2,B_0$ have an invertible minor on the first five sites. The rank loss is the differential of symmetrization along $A_0=A_1$.
\end{example}

\begin{example}[Two components at a node]\label{node}
Keep $M=6,k=3$ and put $c=(1,1,1,1,1,-3)$. In the same chart the equation becomes
\[
             (1-t)^2(1+3t)+2xt(1-t)-x^2t=0.
\]
At $(0,1)$ its quadratic part in $x,t-1$ is nonsingular. The labelled fibre has $A=(1,1,-3)$ and $B=(1,-3)$. Write the weights as
$(a,az,z,1/a,1/(az),-3/z)$ using these products. The only interior equation sets their sum equal to two, or
\[
               (z+1)(a^2z+az-3a+1)=0 .
\]
Thus the two possible free terms in the flag give the two components. They meet transversely at the two roots of $a^2+4a-1=0$, with $z=-1$.
\end{example}

\begin{lemma}\label{codim}
The nonsmooth locus of $f$ has codimension at least two in the weight torus.
\end{lemma}
\begin{proof}
Over the boundary-smooth base, singular curves form a proper closed subset (the vertex trinomial is smooth). In each singular fibre the noninvertible locus has dimension at most $g-1$ by Theorem~\ref{flags}. This gives the bound there.

A boundary singularity requires a collision of two labels. Each collision pulls back to an irreducible divisor in the weight torus, since the label ratio is a primitive character. We show each has a point smooth at the entire boundary. Choose labels with just the prescribed pair equal. At the corresponding double root one interior coefficient can vary the normal derivative. For $r=0$ choose $Ma-kl=d$ with $1\le l\le M/d-1$ by coprimality after division by $d$. The other exponent $M-l-d$ is positive since $M/d\ge2$ and $d\ge2$. This is a monomial of normal order one on the quotient. For $z=0$ use $M-Ma+pl=e$ in precisely the same way. Varying that coefficient makes the curve smooth at the double point. All simple edge points are smooth. Theorem~\ref{flags} realizes the chosen data by nonzero weights. Hence the closed boundary-singularity locus contains no divisor.
\end{proof}

\section{Zero amplitudes and a degeneration of the norm}
For a subset $I$ of sites impose $b_i=0$ there. Say a slot survives if some admissible support avoids $I$.
\begin{proposition}\label{degen}
If every interior slot survives, the norm fibre is reduced at general points of this coordinate subspace. In particular this holds on every coordinate hyperplane.
\end{proposition}
\begin{proof}
Choose integral weights $m_i$ on the remaining sites separating the costs $\sum_{i\in S}m_i$ of distinct supports. Put $b_i=t^{m_i}$ there. Let $h(a,l)$ be the minimum cost in each surviving slot, including on the boundary.

For fixed $(a,l)$ the real relaxation of the window problem with bits between zero and one is integral. With prefix sums $y_0=0$, $y_{j+M}=y_j+l$, every constraint bounds a difference of two $y$'s by an integer, including the forced zero bits. The constraint matrix is a transposed incidence matrix with the fixed column removed, hence totally unimodular. Consequently the optimal point is the unique minimizing binary word.

Whenever $N$ surviving slots have an interior lattice mean $\nu$, their mean cost is at least $h(\nu)$ by averaging the words, since the constraints are affine in the indices. Equality forces the averaged word to be the unique binary optimum. Every word must then be identical. A nonempty word determines its level since every selected site has $a-1$ selected predecessors in range. The two empty slots cannot average to an interior point. Thus equality requires all slots equal to $\nu$.

Substitute $x_\nu=t^{h(\nu)}X_\nu$ and divide each interior relation by $t^{Nh(\nu)}$. Boundary coefficients have at least their minimum orders, and absent ones are zero. Every mixed term disappears at $t=0$. The scalar target has one surviving minimum monomial with nonzero coefficient. The resulting equations at zero are independent equations $X_\nu^N=\text{nonzero constant}$. The monic basis remains valid over the parameter ring, so all $D$ solutions are simple generically. For a single forbidden site cyclic translation moves any proper support off that site.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{global}]
Over nonzero amplitudes pull back the universal norm graph from the labelled coefficient space with its \'etale boundary lift. The graph is smooth because the scalar interior coordinates can be eliminated, leaving the lifted torus times $\A^g$. The amplitude map to that coefficient space is smooth except in codimension at least two by Lemma~\ref{codim} and the \'etale power maps. Smooth base change proves regularity of $\Spec\mathcal A$ there. Finite flatness preserves the codimension bound. Proposition~\ref{degen} gives regularity at generic points over all remaining divisors. The complete intersection therefore satisfies Serre's normality criterion.

Give $b_i$ weight one and $x_{a,l}$ weight $l$. The relations are homogeneous and the grading is positive with degree-zero ring $\C$. Hence the normal ring is connected, so is an integral domain. The generic unital action on the physical space is now an action of a field of degree $D$ on a space of dimension $D$. It is the regular action. Freeness over $R$ implies $\mathcal A=A$. Equality of characteristic polynomials for every linear combination of the charges holds identically by polynomial continuation. A combination separating the finitely many characters in any fibre gives their local lengths as physical joint multiplicities.

Parameters on the regular amplitude base are regular on the constant physical module and remain so after localizing at any point of its support. Finite flatness gives equal local dimensions. Thus $V$ is maximal Cohen--Macaulay and reflexive of rank one. At every regular point it is a line by Auslander--Buchsbaum. Endomorphisms are rational multipliers regular in codimension one, hence $A$ by normality.
\end{proof}

\begin{corollary}[Leading supports]\label{lex}
For any generic linear cost on the sites, the minimizing binary words for the interior slots, together with a basis of the radical, span a primitive lattice of rank $g+c$ in $\Z^M$. This includes the lexicographically greatest words. Equivalently one may use all nonconstant boundary minimizers, including the full word, as radical basis.
\end{corollary}
\begin{proof}
Use the degeneration with $I$ empty, taking integral costs in the chosen chamber. The scaled physical operators specialize to nonzero multiples of the words of least cost. Their characteristic identities with regular multiplication persist since both families are polynomial at zero in the scaled variables. Thus the operators realize the regular action of the split algebra at zero. Its bounded monomials are linearly independent. Any relation among the minimizing masks modulo the radical and $N$ would make a nontrivial bounded product a scalar in this sector, a contradiction. This holds for every $N$, giving the asserted primitivity by Smith form. The boundary minima on each side are successive unions of the cheapest residue classes, so taking successive differences gives the radical basis with its one repeated total omitted.
\end{proof}

\subsection{All patterns of zero amplitudes}
\begin{maintheorem}\label{missing}
Impose $b_i=0$ for $i\in I$, write $R_I=\C[b_j:j\notin I]$ and let $s$ count the surviving interior positions. Delete the other variables and retain just the $s$ surviving norm equations, setting absent coefficients to zero. The resulting algebra $A_I$ is the physical polynomial charge algebra over $R_I$. It is reduced and finite free of rank $N^s$. At every specialization on this subspace,
\[
 \begin{aligned}
 \text{joint multiplicity of }\xi
    &=N^{g-s}\operatorname{length}_\xi (A_I)_b,\\
 \operatorname{length}_\xi A_b
    &=N^{g-s}\operatorname{length}_\xi (A_I)_b .
 \end{aligned}
\]
At general points there are $N^s$ characters, each of multiplicity $N^{g-s}$, and the fibre commutant is a product of $N^s$ full matrices of size $N^{g-s}$. Thus a missing position precludes simplicity everywhere on this subspace. When $s=g$ simplicity holds generically.
\end{maintheorem}
\begin{proof}
A mean of surviving positions which is a lattice point survives. Indeed the mean of their words gives a feasible fractional point for the window problem, so total unimodularity gives a binary one. Thus all missing equations become identities after deleting the missing variables. The resulting quotient of $A\otimes_R R_I$ has the same monic basis rule on the remaining variables. The physical representation factors through it.

Use the costs of Proposition~\ref{degen} on the remaining sites. Its proof applies to the shortened list and gives $N^s$ simple solutions at the scaled limit. Extend the costs by large positive costs at the deleted sites and perturb within the chamber to break all ties. Each surviving minimum is then the same as in the unrestricted problem. Corollary~\ref{lex} implies that the $s$ leading masks are independent modulo the radical and $N$, in the sense that their bounded products have distinct exponent classes. The limiting operators are nonzero multiples of these commuting words. Any nonidentity bounded product has trace zero, since conjugation by some generator multiplies it by a nontrivial phase. Normalizing the $N$th powers to one, character orthogonality on $(\Z/N)^s$ therefore gives all characters with multiplicity $D/N^s$.

The $N^s$ simple branches persist for small nonzero scaling parameter. Their projectors are continuous there and at the limit, so their ranks are unchanged. We give the passage from this one degeneration to the entire subspace. Over the open where the shortened equations are \'etale, the physical module splits locally in the \'etale topology with locally constant ranks on the cover. Every connected component of a finite \'etale cover surjects onto this connected open, so every component has rank $D/N^s$. Thus the action is faithful generically and hence over $R_I$ by freeness. Generic reducedness and the same freeness imply reducedness. The characteristic polynomial of each linear combination is the $N^{g-s}$th power of the regular one for the shortened algebra. Polynomial continuation and separation of the distinct characters give the first identity. Theorem~\ref{global} gives the second, including equality of the underlying supports. The matrix description follows by decomposing the simple generic fibre into its isotypic summands.
\end{proof}

In particular the ratio of multiplicity to local length in the shortened equations depends only on the missing positions. The integer $s$ can be found by difference constraints on prefix sums, without constructing the $N^g$-dimensional representation. At the origin $s=0$, so the shortened algebra is $\C$ while the full norm fibre has length $N^g$.

\section{Physical lines and invariant subspaces}
\subsection{The locus of the regular action}
For an individual character, including a singular point of $X$, one polynomial matrix detects whether the physical action is regular. Use the bounded monomial basis and let $\lambda$ extract its top coefficient. This gives a perfect pairing $\lambda(ab)$ over the entire base. Indeed in the Gram determinant a nonzero entry requires the sum of the two monomial weights to be at least the top weight. All the inequalities must be equalities in any contributing permutation, by summing them. Reduction strictly lowers weight, so only complementary monomials can pair at equality.

For dual bases $e_i,e_i^\vee$ put
\begin{equation}\label{cas}
 C=\sum_i e_i\otimes t(e_i^\vee),\qquad J=\sum_i e_i e_i^\vee,
\end{equation}
where $t$ is the physical action. The following ideal in $A$ also describes the closure of the eigenlines.
\begin{theorem}\label{test}
The ideal of entries of $C$ is the image of evaluation
\[
 \mathfrak a=\operatorname{im}\big(V\otimes_A\operatorname{Hom}_A(V,A)\longrightarrow A\big).
\]
For any point $\xi$ above $b$ the following conditions are equivalent.
\begin{enumerate}[label=(\roman*)]
\item $C(\xi)\ne0$.
\item $V$ is a line at $\xi$.
\item The local Artin algebra at $\xi$ acts faithfully on the corresponding generalized eigenspace.
\item That action is regular.
\item The common right eigenspace at $\xi$ is one-dimensional.
\end{enumerate}
The same test works with left eigenspaces. The blowup of $X$ in $\mathfrak a$ is the closure of the graph of the pair of right and left eigenlines on the simple locus.
\end{theorem}
\begin{proof}
Composition with $\lambda$ identifies the $A$-dual with the $R$-dual. The inverse sends a row $\phi$ to
$v\mapsto\sum_i e_i\phi(t(e_i^\vee)v)$ by the balancing identity for dual bases. This gives the ideal. A unit evaluation splits off a free summand over the local ring, and torsion-freeness and rank one then give (ii). Its converse is immediate.

Local freeness implies (iv) by base change. Write $B$ for the local Artin factor and $W$ for its module. They have the same length by Theorem~\ref{global}. The perfect pairing specializes and restricts to $B$, so its socle is one-dimensional. If the action is faithful, take a vector on which the socle acts nontrivially. Its annihilator is zero because every nonzero ideal meets the socle. It generates by equality of lengths. Conversely regularity gives faithfulness and a one-dimensional socle for $W$, which is the common right eigenspace. If that eigenspace is one-dimensional, the vector-space dual of $W$ is cyclic by Nakayama, hence regular by length, as is $W$ by duality. A one-dimensional left eigenspace gives cyclicity directly. Finally the regular fibre lifts a generator by Nakayama, and a surjection onto a torsion-free rank-one module from the local domain is an isomorphism.

On the simple locus $C$ is a nonzero scalar times the spectral projector, by balancing and the perfect pairing. The projective matrix there is the Segre image of the two lines. The closure of a projective map given by generators of an ideal on an integral scheme is the blowup, by the Rees algebra description. Since the Segre image is closed this proves the last assertion.
\end{proof}

In particular $C^2=JC$ and $\operatorname{tr}C=J$ throughout $X$, by the regular trace identity and balancing. On its nonvanishing open it has rank one, including when $J=0$, by the vanishing of the two-rowed minors on a dense open. Its image is the common eigenkernel. On any open over which $V$ is a line $L$, this kernel is intrinsically $L\otimes\omega_{X/\A^M}^{-1}$. Indeed the balanced tensors in $A\otimes_R A$ identify with $\operatorname{Hom}_A(\operatorname{Hom}_R(A,R),A)$, and $\lambda$ trivializes the dualizing line.

\subsection{Invariant subspaces and arbitrary base change}
Let $T$ be the open of the amplitude space where the entire fibre avoids $V(\mathfrak a)$. Its complement has codimension at least two by normality, finiteness and Theorem~\ref{global}. The open $T$ contains every coupling whose full fibre lies in $X_{\rm reg}$. In particular the smooth points of the scalar map in Theorem~\ref{flags} give such couplings by smooth base change, including points over each prescribed curve with singular boundary. Every \'etale fibre also qualifies. The whole physical module over $T$ comes from a line $L$ on $X_T$, and its geometric fibres are regular since lines over Artin rings are free. At real qubit points each coefficient has adjoint sign $(-1)^{l(a-1)}$ by counting induced edges, so scalar multiples are commuting Hermitian matrices. Thus on real qubit fibres $T$ is precisely the simple joint locus in a full sector.

All of the following identifications hold after arbitrary base change over $T$. First $\End_{A_T}(V_T)=A_T$ since $L$ is invertible. Secondly invariant rank $D-j$ subbundles correspond to $\Hilb^j(X_T/T)$ by tensoring with $L^{-1}$ to obtain ideals. Quotient flatness and rank are preserved, as can be checked after local trivialization over the semilocal finite algebra above each local base. The statement preserves flags.

For every ideal subbundle $I$ in the finite algebra, $\operatorname{Ann}(I)=I^\perp$ for $\lambda(ab)$, since one may multiply a test element of $I$ by every element of the algebra. Orthogonal complement is involutive and commutes with base change since the underlying sequences split locally over the base. It identifies complementary relative Hilbert schemes and reverses flags. In particular the schemes of invariant lines and invariant hyperplanes are both $X_T$, with their full fibre structure.

\subsection{The adjoint and the theta characteristic}
For qubits the geometry also determines the symmetry of a constant bilinear form on the physical space. We use the toric curve itself, so the calculation includes ramified plane covers and singular scalar curves.

\begin{theorem}\label{spin}
Let $N=2$. Take $\delta\in\{0,1\}$ satisfying
\begin{equation}\label{par}
 \frac Md\delta-\frac kd\equiv1,\qquad
 (1-\delta)\frac Me+\frac pe\equiv1\pmod 2.
\end{equation}
There is always such a choice. These are precisely the choices for which the anti-automorphism $h_i\mapsto(-1)^\delta h_i$ preserves a full central sector. In that sector it is the adjoint for a constant nonsingular bilinear form $S$. Let $m$ count the interior points $(a,l)$ with $l$ odd and $a\equiv\delta\bmod2$. On every labelled scalar curve the divisor
\[
 \Theta_\delta=
 \frac{M\delta/d-k/d-1}{2}E_Q+
 \frac{(1-\delta)M/e+p/e-1}{2}E_P
\]
satisfies
\[
  \OO_C(2\Theta_\delta)\simeq\omega_C,\qquad
  h^0(C,\OO_C(\Theta_\delta))=m,\qquad S^T=(-1)^m S .
\]
Over nonzero amplitudes the fixed locus of the induced spectral involution has pure codimension $m$ in $X$. On the line locus the physical line satisfies
$L\otimes\tau^* L\simeq\omega_{X/\A^M}$, where $\tau$ denotes the spectral involution. For $d=e=1$, $(-1)^m=(-1)^{(M^2-1)/8}$.
\end{theorem}
\begin{proof}
Reversing a word contributes the parity of its induced edges. Each selected site in a support at $(a,l)$ has $a-1$ selected predecessors in range. Thus the adjoint acts on each coefficient by $(-1)^{l(a-1+\delta)}$. The single-class boundary words at $Q,P$ have $(a,l)=(k/d,M/d),(1+p/e,M/e)$, respectively. Requiring both signs positive gives \eqref{par} since the reduced edge coordinates are coprime. If $M$ is odd take $\delta=p\bmod2$. Otherwise only the even member of $p,k$ can impose a condition, and only when the associated reduced length $M/e$ or $M/d$ is odd. The radical basis proves the sector assertion. On a full matrix algebra the adjoint is $a\mapsto S^{-1}a^TS$ by innerness of automorphisms, and its square gives $S^T=\epsilon S$ for $\epsilon=\pm1$.

For the geometry let $T_\Delta$ be the toric surface, with invariant divisors $D_O,D_Q,D_P$ in the order of the three marked sides. The equation of $C$ gives its class $(M/e)D_P$, since the other two edges contain the origin. The canonical divisor is minus the sum of the three sides. Therefore
\[
  2D=K_{T_\Delta}+(M/e)D_P+\divi(w^\delta u)
\]
is twice an integral Weil divisor $D$ with restriction $\Theta_\delta$. Adjunction applies since the vertices are avoided. Restriction of sections of $\OO(D)$ to $C$ is an isomorphism. Indeed $\OO(D-C)$ has no sections by negative degree on the plane cover, and its first cohomology vanishes. For the latter fact, every invariant Weil divisor sheaf on this surface is a direct summand of the pushforward of a line bundle on $\PP^2$. Pull the three ray coefficients back with the ramification indices and take invariants in the finite pushforward. On each toric chart the invariant Laurent monomials satisfy precisely the original inequalities on that chart. The vanishing follows from $H^1(\PP^2,\OO(b))=0$ for every $b$. The plane pullback of $D-C$ has degree $(-3-M)/2$ in the unramified case, and in general is negative since the pullback of $K_{T_\Delta}$ has degree $-1-d-e$ and $C$ has plane degree $M$.

The section monomials $w^ju^i$ for $D$ are precisely those for which $w^{2j+\delta}u^{2i+1}$ belongs to the interior of $\Delta$, by the three inequalities for $2D$. This proves the count. In the primitive case, writing $P,Q$ for the two points, this theta class is $(M-3)P/2-(k+1)(Q-P)/2$, with division in the torsion term taken modulo $M$.

The fixed locus on the universal norm graph sets the $m$ indicated interior coordinates to zero. Indeed the two positions in each determinant monomial have the same parity in each coordinate since their mean is integral. Their signs cancel, so the involution acts over the scalar base. Pullback to the nonzero amplitude space is faithfully flat by Theorem~\ref{flags} and the power maps. More explicitly the lifted label torus is obtained by adjoining the central roots, and the amplitude torus over it and the weight torus is a surjective finite \'etale cover of their fibre product, by primitivity of the radical. Thus the codimension is $m$. There is a fixed point on the line locus. Choose any fixed point on the universal graph and lift the scalar data at a smooth point of $f$, possible by the construction with local free terms. The total spectral cover is smooth there by base change.

Write $\beta(v,w)=v^TSw$. Finite duality identifies the adjoint twist of $V$ with $\operatorname{Hom}_A(V,\omega_{A/R})$ by the perfect pairing
\[
                  \Psi(v,w)(a)=\beta(av,w).
\]
Indeed evaluation at one identifies this dual with $\operatorname{Hom}_R(V,R)$. This proves the line formula. Moreover $\Psi(w,v)=\epsilon\,\Psi(v,w)\circ\tau$ and $\lambda\circ\tau=(-1)^m\lambda$ by the top monomial. At the fixed point just constructed, the pairing in the basis $\lambda$ is nondegenerate on a one-dimensional vector space. Hence $\epsilon=(-1)^m$.

For completeness, for primitive sides the trace of the adjoint on matrices is $\epsilon 2^g$. In the word basis this is the Gauss sum of the quadratic refinement on $\F_2^M/\langle\mathbf1\rangle$ given by induced edge count plus $\delta$ times weight. It is cyclically invariant with nondegenerate polar form. On this module all invariant nonsingular alternating forms are cyclically isometric. Indeed $t^M-1$ has simple roots, and the nontrivial irreducible factors occur once. Distinct reciprocal factors pair perfectly and one can rescale either member. On a self-reciprocal field factor the form is $\Tr(c x\bar y)$ with bar the involution inverting $t$ and $c$ in the fixed field, by trace duality and symmetry. Rescaling uses surjectivity of the finite-field norm. A cyclically invariant quadratic refinement is unique since there is no invariant linear form. We can thus use the even-weight model and weight divided by two modulo two, with polar form the dot product. Its Gauss sum is $\operatorname{Re}(1+i)^M$, giving the last sign.
\end{proof}

If $m$ is odd, the involution has no fixed joint character on a simple physical fibre. Distinct character lines pair to zero unless their characters are exchanged by $\tau$. A fixed line would carry a perfect alternating form.

When $\delta=0$ and $m$ is odd, every complex linear combination $H$ of the generators has characteristic polynomial
$\bigl(\operatorname{Pf}(S(zI-H))/\operatorname{Pf}(S)\bigr)^2$.
Every Jordan size at each eigenvalue occurs evenly. Indeed on its generalized eigenspace the alternating form is nondegenerate by orthogonality of distinct primary spaces. For $B=H-\lambda_0 I$ there, the form $\beta(B^{j-1}v,w)$ on $\ker B^j$ has radical $\ker B^{j-1}+B\ker B^{j+1}$, since $(\ker B^j)^\perp=\operatorname{im}B^j$. Its rank counts the blocks of size $j$. For $\delta=1$ the adjoint instead gives matching Jordan sizes at opposite energies.

When $m=1$ there is also a norm identity. The fixed algebra $A^\tau$ has the bounded monomial basis in the unchanged coordinates. Indeed the norm equations are invariant, so the sole changed coordinate $x$ occurs only squared. Its own monic equation eliminates $x^2$ and the other equations give a monic presentation in the remaining coordinates by the same strict weights. Thus $A=A^\tau\oplus xA^\tau$ with the fixed algebra Frobenius. On the open $T$ the direct image of $L$ to $\Spec A^\tau$ is a rank-two bundle with a perfect alternating form valued in the dualizing line of the fixed algebra, by the same finite duality. Taking determinants gives trivial norm of $L$ there, including through $x=0$. This applies in particular at eleven sites and range two.

\section{Fixing just the top central word}\label{partial}
The product of the generators determines one central character value, leaving the remaining values free. This is also the convention in the periodic root equations of Zheng, Pozsgay and Chen \cite[Supplement, \S\S2.3--2.4]{ZPC}. The following result counts their solutions in polynomial coordinates, including collisions.

Fix the eigenvalue $\chi$ of the ordered product of all the $h_j$, with a constant normalization making its order $N$. Equivalently fix the phase in $T_k$, even if some amplitudes vanish. In \eqref{det} introduce variables for \emph{all} nonvertex coefficients. Call the resulting algebra $B_\chi$. Denote the $c-1$ boundary variables by $y$, their monic equations by $f(y)=0$, and the interior variables by $x$. For a full central character $\nu$ over $\chi$ write $y_\nu$ for the boundary coefficients and $A_\nu$ for its algebra in Theorem~\ref{global}.

\begin{theorem}\label{top}
$B_\chi$ is reduced, finite free of rank $N^{g+c-1}$, with normalization and conductor
\[
 \widetilde B_\chi=\prod_{\nu\mid\chi} A_\nu,\qquad
 (B_\chi:\widetilde B_\chi)=
 \prod_{\nu\mid\chi}\det\!\left(\frac{\partial f}{\partial y}(y_\nu)\right) A_\nu .
\]
The empty determinant is one. On the $\chi$-part of the regular word representation, the joint algebraic multiplicity at any coupling is $D$ times the local length in this coefficient scheme. Over the polynomial ring its commutant there is $\prod_{\nu\mid\chi}\operatorname{Mat}_D(A_\nu)$.
\end{theorem}

\begin{proof}
The top vector is primitive in the radical. There are $N^{c-1}$ extensions of the fixed phase. The monic division in Section~\ref{norm} applies to all nonvertex coefficients, and the interior monomials with exponents below $N$ form a basis over $R[y]/(f)$. The latter ring is free of rank $N^{c-1}$ over $R$. Its sections $y_\nu$ are distinct over the fraction field. Indeed the single-class words occur as separate amplitude monomials at the first lattice step on each sloping side. A side of length one uses the top word. Their central values distinguish the characters by the radical basis. This proves generic splitting of the boundary equations, and freeness embeds $B_\chi$ into the product. Normality of each factor proves the normalization assertion.

For the conductor it suffices, by the common interior basis, to compute the boundary values supported on just one section. Write
\[
 f_i(y)-f_i(y_\nu)=\sum_j L_{ij}(y)(y_j-y_{\nu,j})
\]
by changing one coordinate at a time. The determinant of $L$ vanishes on every other section and has the stated Jacobian value on this one. Its coefficient at $\prod y_j^{N-1}$ in the bounded basis is one. Indeed the diagonal pure powers give that monomial. Differencing a monomial in column $j$ reduces its weight by at least the weight of $y_j$, and all other terms in row $i$ started strictly below $N$ times the weight of $y_i$. Monic reduction cannot increase weight. Over the fraction field any class supported on this section is a scalar times the determinant, and extracting this top coefficient forces that scalar into $R$. Such classes on the separate sections give precisely the conductor, since multiplication by each factor idempotent must preserve membership in the original ring.

Every simple block in the regular representation occurs $D$ times. Over the fraction field the characteristic polynomial of every polynomial in the transfers is therefore the $D$th power of its regular characteristic polynomial on $B_\chi$. Both sides specialize everywhere. At a given fibre take a linear combination separating the distinct characters to read off all the local lengths. An intertwiner between distinct central sectors vanishes generically by their boundary characters, hence vanishes over $R$ by torsion freeness. The diagonal blocks now follow from Theorem~\ref{global}.
\end{proof}

\begin{corollary}\label{zpc}
For the periodic range-two qubit chain at every $M>4$, put
$c=\gcd(M,3)+\gcd(M,2)-1$. In either eigenspace of $\prod X_j$ the polynomial system \cite[Supplement, (S86)--(S92)]{ZPC} has length $2^{(M+c-2)/2}$. Each local length is multiplied by $2^{(M-c)/2}$ in the physical joint spectrum, also at zero couplings.
\end{corollary}
\begin{proof}
Use $N=2,k=3$ and the top word normalized to $\prod X_j$. With $L=T_1(u)$ and $P=T_2(-u)$, expansion of the two-by-two determinant gives
\[
\begin{aligned}
 L(u)L(-u)&=\Phi_1(u^2;c_i)+P(u)+P(-u),\\
 P(u)P(-u)&=\Phi_2(u^2;c_i)+\chi u^M\prod_i b_i\big(L(u)+(-1)^M L(-u)\big).
\end{aligned}
\]
Here the arguments $c_i=b_i^2$ denote the scalar weights. The first scalar source is the trace of the scalar three-colour companion product, and the second is the trace of its second exterior power, by the column paths at $q=1$. Thus these are precisely the two reflected equations. Take $L(0)=1$ with degree at most $\lfloor M/3\rfloor$ and allow every coefficient from $\lceil M/2\rceil$ through $\lfloor 2M/3\rfloor$ for $P$. This includes the zero polynomial and all degree drops. The ordered words applied to any computational basis vector give all basis vectors up to sign, identifying the spin space with the regular word representation. Theorem~\ref{top} applies. The lengths count coefficient pairs, without ordering the roots of either polynomial.
\end{proof}

\subsection{Two finite spectra}
At eight sites, with first two amplitudes $7/10,1/2$ and the rest one, take $L=1+a u+b u^2$ and $P=f u^4+j u^5$. The window counts give
\[
 f^2=(37+35\chi)/50,\quad b^2=411/50+2f,\quad
 a^2=337/50+2b,\quad j^2=-493/200-7\chi b/10.
\]
No right side vanishes. This gives $16$ distinct pairs per parity, each of multiplicity eight, as in \cite[Table S1]{ZPC}.

At twelve sites with all amplitudes one, it is useful to distinguish the $45$ rows of \cite[Table S2]{ZPC} from the $89$ individual joint characters. For fixed $L$ and even part of $P$, fusion allows both signs of the odd fused coefficient when it is nonzero. Reversing this sign is $P(u)\mapsto P(-u)$. Write
\[
 L=1+a u+b u^2+d' u^3+e' u^4,\qquad P=f u^6+j u^7+h u^8 .
\]
The nonconstant coefficients in the two scalar sources, starting at $u^2$ and $u^{12}$ and proceeding by twos, are $(-12,42,-40,3)$ and $(2,24,3)$. Indeed the first counts closed walks of steps one and three with signs, the second those of steps two and three. For $r,s$ steps of two given lengths the count on a labelled circle is $12\binom{r+s}{r}/(r+s)$ by marking a step. Put $t=a^2$. The equations reduce to
\[
\begin{aligned}
 (e'-3\chi)(e'+\chi)^3&=0,& h&=((e')^2-3)/2,& f^2&=2+2\chi,\\
 b&=(t-12)/2,& 2ad'&=b^2+2e'-42,&
 (d')^2&=2be'+40-2f,\\
 j^2&=2fh-24-2\chi b .
\end{aligned}
\]
For each boundary value form the quartic
\[
 W(t)=16\big((b^2+2e'-42)^2-4t(2be'+40-2f)\big).
\]
\begin{center}
\begin{tabular}{@{}rrrrrrr@{}}\toprule
$\chi$&$e'$&$f$&$\operatorname{ord}_0 W$&Pairs&Orbits under $j\mapsto-j$&Length\\\midrule
1&3&2&2&9&5&16\\
1&3&$-2$&1&16&8&16\\
1&$-1$&2&0&16&8&48\\
1&$-1$&$-2$&0&16&8&48\\
$-1$&$-3$&0&0&16&8&32\\
$-1$&1&0&0&16&8&96\\\bottomrule
\end{tabular}
\end{center}
After removal of its power of $t$, each quartic is coprime to its derivative and to $2fh-24-2\chi b$, by direct division. Thus every nonzero root gives four pairs. At zero the first row has $d'=j=0$, and the second has $(d')^2=8$, $j^2=-24$. The boundary multiplicity is three for $e'=-\chi$ and one otherwise, with a further factor two for $f=0$. The interior algebra is free of rank $16$ over the boundary. Each nonzero root gives simple solutions relative to the boundary by elimination, so the single remaining pair in the first row has length eight. All sixteen pairs in the second row have length one. This gives the last column, with physical multiplier $16$. In particular the reflection-fixed pair at zero energy has multiplicity $128$. At real amplitudes the coefficients are normal, so these counts determine joint eigenspace dimensions even when the coefficient scheme is nonreduced.

\begin{question}
Can the nonfree locus of the physical module over nonzero amplitudes be described solely from the local modules and flags at the singularities of the scalar curve and the auxiliary determinant, without constructing matrices of size $N^g$?
\end{question}

\end{document}